\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.1in]{geometry}
\usepackage{alltt}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{url}
\usepackage[section]{placeins}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Lean 4 formalization of the area law for three-dimensional U(1) lattice gauge theory with the Wilson action}, pdfauthor={Tejasvi Singh Tomar}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\Kstar}{K_*}
\newcommand{\vCb}{v_{\mathrm{Cb}}(0)}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\title{A Lean 4 formalization of the area law for three-dimensional $U(1)$ lattice gauge theory with the
Wilson action}
\author{Tejasvi Singh Tomar\\ ORCID 0000-0003-4668-3639}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
In three-dimensional $U(1)$ lattice gauge theory with the Wilson action, static charges are confined at every
coupling: rectangular Wilson loops obey an area law, uniformly in the finite box. This was proved recently by the author in a separate paper;
the proof runs to over three hundred pages with its supplement and adapts the Debye-screening analysis of Brydges and
Federbush and the multiscale expansion of G\"opfert and Mack. We
describe a formalization of this proof in Lean 4 with Mathlib, which also covers the paper's corollaries and its appendix
on comparing Wilson and Villain loops. The formal theorems take no hypotheses and use only the standard axioms of Lean.
The proof became formalizable through explicit interfaces between its parts,
written-out versions of the steps that the paper adapts from the literature or leaves out, and certified values for every
numerical constant. The formalization also yielded 70 corrections and improvements to the paper, none of which
changes its main results.
\end{abstract}

\tableofcontents

\section{Introduction}\label{s:intro}

In three-dimensional $U(1)$ lattice gauge theory, Polyakov's mechanism predicts that static charges are confined at every
coupling: magnetic monopoles form a plasma that screens the magnetic field, and the electric flux between two
opposite charges is squeezed into a tube of finite tension, so that their energy grows linearly with their distance. In
the lattice model, the Wilson loop of a rectangle with sides $R$ and $T$ describes such a pair at distance $R$ over a
time $T$, and confinement means that it decays exponentially in the area $RT$. G\"opfert and Mack [GM82] proved confinement at every coupling for the Villain action.
For the Wilson action it remained open until the author's paper [U1]. This paper describes a formalization of that proof
in Lean~4. We first recall the theorem. Let
$\Lambda\subset\mathbb Z^3$ be a finite box, $\beta>0$ the coupling, and let $\langle\cdot\rangle^W_{\Lambda,\beta}$ be the expectation in the
$U(1)$ Wilson measure on $\Lambda$ with free boundary conditions. For a rectangle $C$ in a coordinate plane, with sides $R$
and $T$, write $\theta_C$ for the sum of the link angles around $C$.

\begin{theorem}[{[U1, Theorem 1.2]}]\label{thm:main}
There is a constant $c$ such that for every $\beta>0$ there are $\sigma(\beta)>0$ and $R_1(\beta)$ with
\[
\langle\cos\theta_C\rangle^W_{\Lambda,\beta}\le\exp\bigl(-\sigma(\beta)RT+c(R+T)\bigr)
\]
for every rectangle $C$ in a coordinate plane with $\min(R,T)\ge R_1(\beta)$ and every finite box $\Lambda\supseteq C$. Moreover,
for every $K>\Kstar=377.38$ there is $\beta_0(K)$ such that for $\beta\ge\beta_0(K)$ one can take
$\sigma(\beta)\ge1.35\cdot10^{-4}c_gc_L(K\beta)^{-1/2}e^{-2.49436K\beta}$, with $c_g=\frac14$ and $c_L=1.6\cdot10^{-19}$, and for $\beta<\beta_0(K)$ the values of $\sigma$ and
$R_1$ chosen at $\beta_0(K)$.
\end{theorem}

From here on, numbers of sections, results and displays without further indication refer to [U1], and sections of this
paper are cited with the sign~\S. [U1] also deduces an area law for compact gauge groups $G\subseteq U(n)$ that contain
the scalars, with or without a Higgs field blind to the centre of $U(n)$ (Corollary 1.3), and for the Georgi--Glashow model at infinite
Higgs coupling (Corollary 1.4). Appendix~E of [U1] shows why the proof compares the Wilson loop with Villain loops in which some couplings are infinite:
on every finite box, an inequality between Wilson and Villain loops that holds for all charges, even with a perimeter factor, forces the
Villain side to contain arbitrarily large couplings (Corollary E.4 and Proposition E.6).

The proof in [U1] is long, 155 pages with Parts S1 and S2 of its supplement and 185 more in Part S4, and its core carries over
the Debye-screening analysis of Brydges and Federbush [BF80] and the multiscale expansion of G\"opfert and Mack [GM82] to new
domains, ``with changes'' and with all constants explicit. A proof of this kind is hard to check by reading, and the sources
it adapts contain steps that need correction; [U1] itself notes one in a tree-graph count of [B78]. A formal proof checks
every step and every constant, including those of the adapted arguments.

We formalize Theorem~\ref{thm:main}, both corollaries, Fr\"ohlich's comparison (Proposition 9.1) and all results of
Appendix~E in Lean~4 [Lean4] with Mathlib [Mathlib]. Seventeen Lean theorems (Theorem~\ref{thm:formal} and
Table~\ref{tab:formal}) state these results and the infinite-volume form of the area law (Remark 8.1).

The proof in [U1] has four steps, which Section 8 combines into a chain. A comparison (Section 2) bounds the Wilson loop
by an average of Villain expectations at the coupling $\tau=K\beta$ over random sets of frozen plaquettes, whose Villain
coupling is infinite. A deterministic regularization (Sections 3--4) turns each frozen set into a slit domain with good
geometry, in which the frozen plaquettes are insulating walls. On each slit domain, an iterated Mayer expansion down to the Debye scale and a single-scale expansion, built on [BF80] and [GM82]
(Sections 6--7), prove a deterministic area law in terms of the minimal cut area, the least number of
unfrozen plaquettes in an integer $2$-chain bounded by the loop. A Peierls estimate, which [U1]
calls the min-cut lower tail and we call the contour bound (Section 5), shows that this area is close to $RT$ outside a rare
event. Section 9 deduces the corollaries. Appendix~E stands apart from this chain; its proofs combine the dual formula for
Gibbs expectations, Ginibre's inequality, Gaussian sums over lattices and H\"older's inequality with two computations on the
boundary of a cube.

We organized the formal proof as a chain of interfaces, that is, Lean structures and propositions that state exactly what
one part of the proof passes to the next, so that the parts could be formalized independently and the assembly checked separately
(\S\ref{s:arch}). Before formalizing the steps that [U1] adapts from the literature, we wrote each of them out as a
self-contained document that states its inputs and outputs, and during the formalization we did the same for the steps
that [U1] leaves out. Each document was checked line by line in a separate review, and the formal proof follows these nine documents
(\S\ref{s:blueprints}). Every numerical constant of the proof is certified in Lean by
kernel-checked computations, and the kernel itself decides the two rational inequalities behind the bounds on Watson's
integral (\S\ref{s:numerics}). Appendix~E is formalized with the same definitions (\S\ref{s:appE}). We also compiled a list
of corrections and improvements to [U1], each with replacement text (\S\ref{s:findings}).

\emph{Related work.} Long proofs have been formalized before, among them the odd order theorem in Coq [GAA+13], the Kepler
conjecture in HOL Light and Isabelle [HAB+17] and the main theorem of the Liquid Tensor Experiment in Lean [Sch22, LTE22]. As
in the formalization of the sphere eversion theorem [vDMN23], large parts of our formal proof follow informal documents
written for it; here they are the written-out proofs of \S\ref{s:blueprints}, which also state the inputs and outputs of each
part.

\section{The Lean statements}\label{s:statement}

The results of [U1] that we formalize are stated by the following theorems. We then give the main definitions in Lean
syntax, with mathematical symbols for readability. All names are in the namespace \lean{U1}.

\begin{theorem}[formal]\label{thm:formal}
The seventeen theorems of Table~\ref{tab:formal} take no hypotheses, and for each of them \lean{\#print axioms} lists
\lean{propext}, \lean{Classical.choice} and \lean{Quot.sound} and nothing else. They formalize the two assertions of
Theorem~\ref{thm:main}, the infinite-volume form of the area law ([U1, Remark 8.1]), Corollaries 1.3 and 1.4 of [U1],
each in a form relative to the area law of the $U(1)$ model and in a weaker form, Fr\"ohlich's comparison (Proposition 9.1) and the eight results of
[U1, Appendix~E]; the seventeenth, \lean{setting\_realized}, checks the definition of the realized weights of
Proposition E.6.
\end{theorem}

\begin{table}[ht]
\centering\small
\begin{tabular}{lll}
\toprule
{[U1]} & statement & theorem\\
\midrule
Theorem 1.2, first assertion & \lean{AreaLaw} & \lean{Main.thm\_1\_2}\\
Theorem 1.2, second assertion & \lean{AreaLawExplicit} & \lean{Main.thm\_1\_2\_explicit}\\
Remark 8.1 & & \lean{Main.rem\_8\_1}\\
Corollary 1.3, relative form & \lean{Cor13} & \lean{Main.cor\_1\_3\_rel}\\
Corollary 1.3, weaker form & & \lean{Main.cor\_1\_3}\\
Corollary 1.4, relative form & \lean{Cor14} & \lean{Main.cor\_1\_4\_rel}\\
Corollary 1.4, weaker form & & \lean{Main.cor\_1\_4}\\
Proposition 9.1 & \lean{Prop91} & \lean{Main.prop\_9\_1}\\
Lemma E.1 & \lean{LemmaE1} & \lean{lem\_E\_1}\\
Theorem E.2 & \lean{TheoremE2} & \lean{thm\_E\_2}\\
Lemma E.3 & \lean{LemmaE3} & \lean{lem\_E\_3}\\
Corollary E.4 & \lean{CorollaryE4} & \lean{cor\_E\_4}\\
Proposition E.6 & \lean{PropositionE6} & \lean{prop\_E\_6}\\
Theorem E.8 & \lean{TheoremE8} & \lean{thm\_E\_8}\\
Proposition E.10 & \lean{PropositionE10} & \lean{prop\_E\_10}\\
Proposition E.12 & \lean{PropositionE12} & \lean{prop\_E\_12}\\
realized weights of Proposition E.6 & \lean{RealizedWeightSpec} & \lean{setting\_realized}\\
\bottomrule
\end{tabular}
\caption{The seventeen theorems of Theorem~\ref{thm:formal} and the statements they prove. The names of the first eight
rows are in the namespace \lean{U1} (theorems in \lean{U1/MainTheorem.lean}), those of the last nine in
\lean{U1.AppendixE} (statements in \lean{U1/AppendixE/Statements.lean}, theorems in
\lean{U1/AppendixEMain.lean}).}\label{tab:formal}
\end{table}

\paragraph{Lattice and model.} Sites are points of $\mathbb Z^3$. Bonds, plaquettes and cubes carry their orientations and
incidence numbers, and the boundary maps satisfy $\partial\partial=0$ (\lean{bd1\_bd2}). A box is a product of three integer
intervals; \lean{Box.complex} is the finite $2$-complex of its bonds and plaquettes. The angle group is
$\mathbb T=\mathbb R/2\pi\mathbb Z$. On $\mathbb T^E$, with $E$ the set of bonds of a finite complex, \lean{FinComplex.wilsonExp} is the expectation for the probability measure
proportional to $\prod_p e^{\beta\cos\theta_p}\,d\theta$, and the expectation of a constant is that constant (\lean{wilsonExp\_const}).
The Villain measure at coupling $t$ has the Villain weight $\tilde v_t(\theta_p)$ in place of $e^{\beta\cos\theta_p}$, where
$\tilde v_t(\theta)=\sum_{n\in\mathbb Z}e^{-n^2/(2t)}e^{in\theta}=(2\pi t)^{1/2}\sum_{m\in\mathbb Z}e^{-t(\theta-2\pi m)^2/2}$.
A rectangle \lean{C : Rect} lies in a coordinate plane and has sides \lean{C.R}, \lean{C.T}; the loop that [U1] calls $C$, its
boundary, is \lean{C.chain},
traversed first along the side of length \lean{C.R} (\lean{Rect.chain\_eq\_loop}). For a box \lean{B : Box} (the box $\Lambda$ of [U1]), the predicate \lean{C.InBox B} says
$\Lambda\supseteq C$. Then \lean{B.wilsonLoop \(\beta\) C.chain} is $\langle\cos\theta_C\rangle^W_{\Lambda,\beta}$ with free boundary
conditions.

In Lean, the first assertion of Theorem~\ref{thm:main} reads

\begin{alltt}
def AreaLawAt (\(\beta\) \(\sigma\) : \(\mathbb{R}\)) (R\(\sb1\) : \(\mathbb{N}\)) (c : \(\mathbb{R}\)) : Prop :=
  \(\forall\) C : Rect, R\(\sb1\) \(\le\) C.R \(\to\) R\(\sb1\) \(\le\) C.T \(\to\) \(\forall\) B : Box, C.InBox B \(\to\)
    B.wilsonLoop \(\beta\) C.chain \(\le\) Real.exp (-\(\sigma\) * C.R * C.T + c * (C.R + C.T))

def AreaLaw : Prop :=
  \(\exists\) c : \(\mathbb{R}\), \(\forall\) \(\beta\) : \(\mathbb{R}\), 0 < \(\beta\) \(\to\) \(\exists\) \(\sigma\) : \(\mathbb{R}\), 0 < \(\sigma\) \(\wedge\) \(\exists\) R\(\sb1\) : \(\mathbb{N}\), AreaLawAt \(\beta\) \(\sigma\) R\(\sb1\) c
\end{alltt}

and the second reads

\begin{alltt}
def AreaLawExplicit : Prop :=
  \(\exists\) c : \(\mathbb{R}\), \(\forall\) K : \(\mathbb{R}\), Kstar < K \(\to\) \(\exists\) \(\beta\sb0\) : \(\mathbb{R}\), 0 < \(\beta\sb0\) \(\wedge\)
    \(\exists\) \(\sigma\) : \(\mathbb{R}\) \(\to\) \(\mathbb{R}\), \(\exists\) R\(\sb1\) : \(\mathbb{R}\) \(\to\) \(\mathbb{N}\),
    (\(\forall\) \(\beta\), \(\beta\sb0\) \(\le\) \(\beta\) \(\to\)
      1.35e-4 * (1/4) * 1.6e-19 * (K * \(\beta\)) ^ (-(1:\(\mathbb{R}\))/2)
        * Real.exp (-2.49436 * (K * \(\beta\))) \(\le\) \(\sigma\) \(\beta\)) \(\wedge\)
    \(\forall\) \(\beta\), 0 < \(\beta\) \(\to\) AreaLawAt \(\beta\) (\(\sigma\) (max \(\beta\) \(\beta\sb0\))) (R\(\sb1\) (max \(\beta\) \(\beta\sb0\))) c
\end{alltt}

with \lean{Kstar} $=377.38$. We compare these statements with [U1]. In the order of the quantifiers, the perimeter constant
$c$ comes before $\beta$, and before $K$ in the second assertion, as in [U1]. For the first assertion alone this is no
restriction, as [U1] notes after Theorem 1.2: a constant $c$ that depends on $\beta$ can be replaced by $c=0$ if $\sigma$ is
halved and $R_1$ is enlarged. In the second assertion it is a restriction, since there halving $\sigma$ would also halve the explicit lower bound on the
string tension. The statements are also
uniform in the box, since \lean{AreaLawAt} quantifies over all rectangles with
$\min(R,T)\ge R_1$ and all boxes that contain them, with free boundary conditions, so no infinite-volume limit and no other boundary
condition enters the statement. In the explicit string tension, the constants are those of [U1, Theorem 1.2] with
$c_g=\frac14$ and $c_L=1.6\cdot10^{-19}$ substituted, and for $\beta<\beta_0(K)$ the bound holds with the values chosen at
$\beta_0(K)$, as in Theorem~\ref{thm:main}. Finally, as in [U1], the second assertion implies the first with the same $c$;
\lean{AreaLawExplicit.toAreaLaw} proves this with $K=378$.

For the corollaries, \lean{U1.Cor13} states Corollary 1.3 relative to the area law: for every closed subgroup
$G\subseteq U(n)$ that contains the scalars and every $\beta>0$, the area law of the $U(1)$ model at coupling $2n\beta$ with
constants $(\sigma,R_1,c)$ implies $|\langle\mathrm{Tr}\,U_C\rangle|\le2n\exp(-\sigma RT+c(R+T))$ for the $G$ model at $\beta$. The
Higgs field $\varphi$ may take values in any probability space, enters through a homomorphism $\rho$ of $G$ that is trivial on the scalars,
and has any nonnegative integrable weight $h$ with positive integral. Similarly, \lean{U1.Cor14} states Corollary 1.4: in every finite box
the $SU(2)$ model with a unit adjoint Higgs field converges, as the hopping coupling $\kappa\to\infty$, to the $U(1)$ Wilson
model in the sense of expectations of continuous gauge-invariant functions (Proposition 9.3), and the area law of the $U(1)$
model at $\beta$ with constants $(\sigma,R_1,c)$ gives the same area law for the limits of the Wilson loops of the $SU(2)$
model (Corollary 9.4). With \lean{thm\_1\_2}, \lean{Cor13} gives Corollary 1.3 with the constants
$\sigma(2n\beta)$, $R_1(2n\beta)$ and $c$, which depend on $G$ only through $n$, and \lean{Cor14} gives Corollary 1.4 with
the constants $\sigma(\beta)$, $R_1(\beta)$ and $c$. \lean{Cor13.of\_areaLaw} and
\lean{Cor14.of\_areaLaw} combine \lean{Cor13} and \lean{Cor14} with \lean{AreaLaw} into the weaker forms
\lean{Main.cor\_1\_3}, in which $\sigma$ and $R_1$ are chosen after $G$, and \lean{Main.cor\_1\_4}, in which the limit
model has an area law with its own $\sigma$ and $R_1$, not necessarily those of the $U(1)$ model.

The following formal statements are more general than those of [U1], but the paper's proofs cover them.
\begin{itemize}
\item \lean{U1.Prop91} includes the Higgs weight of Corollary 9.2. It holds, as Proposition 9.1 does, on every finite
$2$-complex whose plaquettes are attached along closed edge paths and for every closed edge path $\ell$, and it allows every
Higgs weight $h$ that \lean{U1.Cor13} allows. With weight $1$ it is Proposition 9.1, and on a box it is the first assertion of Corollary 9.2, which [U1]
states on boxes only.
\item In Corollaries 1.3 and 9.2 the map $\rho$ is any group homomorphism trivial on the scalars, whereas the paper has a
representation, and only the composite $(U,\varphi)\mapsto h((\rho(U_e))_e,\varphi)$ needs to be measurable and integrable. The
paper's proof uses only $\rho(zU)=\rho(U)$ for scalar $z$.
\end{itemize}

\paragraph{Appendix E.} Each of the eight results of [U1, Appendix~E] is a closed proposition in
\lean{U1/AppendixE/Statements.lean}. The statements are typed on objects of Section~2 of [U1] that the main formalization defines: finite
$2$-complexes, the Villain weights $\tilde v_t$, the Wilson expectation, the frozen expectation and the Bessel functions
$I_\nu$. The setting of the appendix is defined on top of them: the Fourier coefficients $c_k(w)$ for normalized Haar measure
on $\mathbb T$, plaquette weights, weights of Ginibre type, Villain mixtures with couplings at most $\tau$, the Gibbs
expectations $\langle\cdot\rangle_{X,w}$, the dual sums $\hat Z(n)$ of [U1, Lemma E.1], realized weights, and the boundary of
the unit cube with its outward normals. The following conventions differ from the statements in [U1] without adding hypotheses, and those on $\tau$ and on the face $p_0$ make some
statements slightly stronger. The coupling bound $\tau$ of a Villain mixture may be any real number. For $\tau<0$ there is no Villain mixture,
and for $\tau=0$ the bounds $e^{-\kappa k^2/(2\tau)}$ of Theorem E.2(a), with $\kappa>0$ determined by the complex and the
loop, read $e^0=1$, since division by zero gives $0$ in Lean. Theorem E.8 and Proposition E.12 hold at every face $p_0$ of the
cube, whereas the paper fixes one. Theorem E.8 does not assume $t>0$, since the condition $e^{-1/(2t)}=15/16$ forces it. In Proposition E.6 the weights
of Ginibre type are the normalized exponentials $e^f/\int e^f\,d\varphi/2\pi$ with $f=\sum_{j\le J}\lambda_j\cos j\varphi$, all $\lambda_j\ge0$, and one
cutoff $J$ for all plaquettes; every finite family of plaquette weights of Ginibre type has this form
(\lean{exists\_ginibreWeight\_family}). \S\ref{s:appE} maps the statements to the paper.

The audit of the main results (\S\ref{s:audits}) checks these statements against those of [U1]. Besides the comparison, the audit checks that no statement is true for a
definitional reason: the expectations are normalized and take no junk values, such as the value $0$ that Lean gives to a division by zero, under the hypotheses of the statements. As the partition function is
positive (\lean{integral\_wilsonWeight\_pos}), no expectation degenerates. The statements involve only the definitions of the
models; in particular, no parameter of the proof, such as the constants $\lambda_{\mathrm{PV}}$, $\mu$ and $\kappa_S$ of \S\ref{s:numerics} or the construction, enters a
statement. Throughout the library, each Lean theorem that corresponds to a result of [U1] cites it by its number there, in its docstring.
Some Lean names use the number of the result's LaTeX label instead, for instance \lean{Thm761OfRegSpec} for Theorem 7.57
(label \lean{thm:7.61}); the file \lean{LABELS.tsv} of the archive lists the labels with the numbers the results carry in [U1]. The file
\lean{blueprint/BLUEPRINT.md} maps the definitions and results of [U1] that the statements, the chain and the interface
\lean{U1.R0} of \S\ref{s:arch} involve, among them those of Sections 2 and 9, to their Lean names, and \lean{blueprint/APPENDIX\_E.md} does the same for
Appendix~E.

\section{Architecture}\label{s:arch}

An interface is a Lean structure or proposition that collects the
results passed from one part of the proof to another. The passage from one interface to the next is always a proved
theorem, and hypotheses enter only as arguments of theorems, never as global assumptions.

The first interface is the structure \lean{U1.R0}. For one deterministic construction, it packages the results of [U1] on which
the chain of its Section 8 relies:
\begin{itemize}
\item the construction: for each rectangle $C$ a box $\Lambda^\circ$ with $C\subset\Lambda^\circ\setminus\partial\Lambda^\circ$
(Lemma 3.3(e)) and, for each set $D$ of frozen plaquettes in $\Lambda^\circ$ off its boundary, a hole set and a set of frozen plaquettes that
contains $D$ (property (R1) of Theorem 3.20);
\item the screening mass $\tilde m$, with $m_D/2\le\tilde m\le2m_D$ for large $\tau$, where $m_D$ is the Debye mass;
\item Theorem 7.57, the area law on every output of the construction, with its error term $\eta_S\to0$;
\item Theorem 5.1, the contour bound, for all large $K$, with its error term $\eta_T\to0$.
\end{itemize}
For example, the field that carries Theorem 7.57 reads, with line breaks of our own,

\noindent\begin{minipage}{\linewidth}
\begin{alltt}
  thm_7_61 : \(\forall\) \(\tau\), tau0 \(\le\) \(\tau\) \(\to\) \(\forall\) C : Rect,
    loopScale r0 (mt \(\tau\)) \(\le\) C.R \(\to\) loopScale r0 (mt \(\tau\)) \(\le\) C.T \(\to\)
    \(\forall\) D \(\subseteq\) (box \(\tau\) C).intPlaqs,
      (box \(\tau\) C).slitW (frozen \(\tau\) C D) (holes \(\tau\) C D) \(\tau\) C.flat \(\le\)
        Real.exp (-sigmaV r0 (mt \(\tau\)) \(\tau\) *
            (((box \(\tau\) C).minCutArea (frozen \(\tau\) C D) C.chain : \(\mathbb{R}\))
              - etaS \(\tau\) * C.R * C.T) + cN * (C.R + C.T))
\end{alltt}
\end{minipage}

Here \lean{box}, \lean{frozen} and \lean{holes} are fields of the same structure that give the construction, \lean{slitW} is the
Villain loop on the slit domain, computed from the flat rectangle \lean{C.flat} that the loop bounds, and \lean{minCutArea} is
the minimal cut area of the loop. Of the other names, \lean{tau0} is the threshold in $\tau$ of Theorem 7.57, \lean{r0} the fine side $r_0$ of a
coarse cell, \lean{mt} the screening
mass $\tilde m$, \lean{loopScale r0 (mt \(\tau\))} the lower bound $R_1$ on the sides, \lean{intPlaqs} the set of interior
plaquettes of the box, and \lean{sigmaV}, \lean{etaS} and \lean{cN} are the constants $\sigma_V$, $\eta_S$ and $c_N$ of
Theorem 7.57. The field
thus says that, on the slit domain $G'(D)$ built from $D$, $W_{G'(D)}(C)\le\exp(-\sigma_V[A_{G'(D)}(C)-\eta_SRT]+c_N(R+T))$ for all $\tau\ge\tau_0$, all rectangles
with $\min(R,T)\ge R_1$ and all $D$. The chain of Section 8 uses the field as it stands, without knowing how the
construction produces its objects.

\lean{U1.area\_law\_of\_R0 : U1.R0 \(\to\) U1.AreaLaw} formalizes Section 8. It covers the chain (1.4)--(1.8) at one coupling, the
choice of constants $\sigma=(1-\eta_T-\eta_S)\sigma_V$ and $c=c_N+10$, with $\sigma_V$ and $c_N$ from Theorem 7.57, the bound $4|C|+4\le10(R+T)$ and the case of
small $\beta$ in Remark 8.1, by monotonicity in $\beta$. It uses no numerical value of $\Kstar$ or of $\vCb$, which is half of Watson's integral, only $0<\vCb<\infty$.

The next interface, \lean{U1.R1}, is \lean{U1.R0} without the construction, which becomes data
(\lean{ConstructionMaps}) with a specification (\lean{ConstructionSpec}). For the construction of Sections 3--4 the
specification is proved (\lean{U1.consMaps\_spec}); \lean{U1.R1Cons} is \lean{U1.R1} for this construction.

In \lean{U1.R2} only the screening mass is kept. Theorems 7.57 and 5.1 for the outputs of the
construction become the propositions \lean{U1.Thm761OfRegSpec K r\(\sb0\) \(\tilde{m}\)} and \lean{U1.Thm51OfRegSpec K}, and the
properties of the construction needed in Sections 5--7 become a third, \lean{U1.RegSpec K}. Here \lean{K} is the list of
parameters of the construction (\lean{Construction.ConsParams}), not the constant $K$ of Theorem~\ref{thm:main}. \lean{U1.RegSpec K} says that every valid run of the construction satisfies \lean{Construction.RunSpec}, which collects
Theorems 3.20 and 3.21 in the form the later sections require. A run is the construction applied to one rectangle $C$ and one
frozen set $D$ at given $r_0$, $\tilde m$ and $\tau$; it is valid (\lean{Construction.Valid}) if its scales, defined in
Definition~3.1, satisfy $L_c\ge4$ for the block scale $L_c$ and $\ell\ge308L_c$ for the removal scale $\ell$, and its
rectangle has sides at least the fine block scale $L=r_0L_c$. The canonical point
\lean{U1.R2.canon} fixes $r_0=1$ and the screening mass \lean{Gas.mtCanon lamPV}, with $\lambda_{\mathrm{PV}}=e^{-2213.5}$
(\S\ref{s:numerics}). The bounds on this mass are proved in \lean{mtCanon\_lamPV\_bounds}. All three propositions
are proved:
\begin{itemize}
\item \lean{U1.RegSpec K} by \lean{U1.consMaps\_regSpec} (Sections 3--4);
\item \lean{U1.Thm51OfRegSpec K} by \lean{U1.MinCut.thm\_5\_1\_of\_regSpec} (Section 5), and its form for every $K>\Kstar$ by
\lean{U1.MinCut.thm51Kstar\_of\_regSpec};
\item \lean{U1.Thm761OfRegSpec} at the canonical point by the chain described next.
\end{itemize}

The part of the formalization in \lean{U1/StageC/} covers Sections 6--7 and Appendices A--D of [U1] and the assembly
described here. We call it Stage C, after its directory, which is named after the third stage of the work, not after a
stage of the proof in [U1]. For the third proposition, a family of Stage C data (\lean{U1.StageC.S77.StageCFamily}), the inputs of
Sections 7.7--7.9 for the outputs of the construction, gives Theorem 7.57 on every output. The fields of these data are assembled from the results of Sections 6--7 and
Appendix B into an explicit list: scalar constants, a threshold in $\tau$, and for every valid run of the construction at
large $\tau$ the per-run fields. In turn, all fields of the list are produced from one bound per run: the position bound of
Proposition B.7 (Step 4 of its proof in Section S4.7 of [U1]), which bounds the sum over positions of the activity $Q$ by a product of masses per cell times the
exponential of the fractions of the localized energy $F_1^{\mathrm{loc}}$ returned by Lemma B.8. This bound is proved for every valid run at the canonical point and all large $\tau$
(\lean{U1.StageC.Seed1.qMassRun\_HK}). The theorem \lean{U1.area\_law\_of\_qmass} and its variants turn it into the main
theorem and its corollaries, which \lean{U1/MainTheorem.lean} obtains by applying them.

\begin{table}[ht]
\centering\small
\begin{tabular}{p{0.22\textwidth}p{0.38\textwidth}p{0.3\textwidth}}
\toprule
interface & content & proved by\\
\midrule
\lean{R0} & construction, screening mass, Thm 7.57, Thm 5.1 & \lean{R1.toR0}\\
\lean{R1Cons} & \lean{R1} at the construction of Sections 3--4 & \lean{consMaps\_spec}, \lean{R2.toR1Cons}\\
\lean{R2} & screening mass; with the three propositions below it gives \lean{R1Cons} & \lean{R2.canon}, \lean{mtCanon\_lamPV\_bounds}\\
\lean{RegSpec K} & Theorems 3.20, 3.21 on every valid run & \lean{consMaps\_regSpec}\\
\lean{Thm51OfRegSpec K} & Theorem 5.1 on the outputs & \lean{MinCut.thm\_5\_1\_of\_regSpec}\\
\lean{Thm761OfRegSpec} & Theorem 7.57 on the outputs & \lean{StageC.Assembly.} \lean{leaf\_of\_qmass} with \lean{Seed1.qMassRun\_HK}\\
\bottomrule
\end{tabular}
\caption{The interfaces of the formal proof and the theorems that discharge them.}\label{tab:interfaces}
\end{table}

Table~\ref{tab:interfaces} lists the interfaces. We use them because they make the dependency graph of the proof explicit
and checkable. We formalize the chain of
Section 8 and the corollaries against \lean{U1.R0}, while the parts of the proof are formalized independently against fixed
statements. However, if the hypotheses of an interface are unsatisfiable, all theorems derived from it are vacuous; the main
theorems, which take no hypotheses, discharge every interface on their chain, as the audit of satisfiable hypotheses in
\S\ref{s:audits} records.

\section{The parts of the formal proof, by section of [U1]}\label{s:parts}

We follow the paper's sections. For each part we give the Lean directory, the main results and the points where the formal
proof differs from the paper's. The library has $887$ files and $221{,}290$ lines of Lean. More than half of it, $502$ files
and $122{,}175$ lines in \lean{U1/StageC/}, formalizes the two expansion stages of Sections 6--7 and their
appendices.

\subsection{Sections 2, 8 and 9: the comparison, the chain and the corollaries}
The lattice, the models and the expectations are defined in \lean{U1/Basic/} and \lean{U1/Model/}, and the statements of
Section 2 are in \lean{U1/Reduction/}, which also proves Propositions 2.9 and 2.10; the directories named next hold the
other proofs. Section 9 and the correlation inequalities of Section 2 (Theorem 2.1, Lemma 2.3)
are both in \lean{U1/Correlation/}; the inequalities are proved through positive kernels and the doubling map
$(a,b)\mapsto(a+b,a-b)$ on compact abelian groups. The modified Bessel functions of real order and the mixture of Hartman and Watson [HW74]
behind Lemma 2.2 are in \lean{U1/Special/}, together with the lattice Coulomb and Yukawa kernels. Lemma 2.4 and Theorem 2.5
are in \lean{U1/Annealed/}, the dual representation and the frozen limit (Lemmas 2.7, 2.8) in \lean{U1/Dual/}, and Lemma 2.6
and the threshold $\Kstar$ in \lean{U1/Numerics/}. Cubical chains on boxes, used for
Propositions 2.9 and 2.10 and in Section 5, are in \lean{U1/Cubical/}.

The chain of Section 8 and its infinite-volume form (Remark 8.1) are formalized in \lean{U1/Chain.lean}, and its variants
for the other main results and the later interfaces in the other files \lean{U1/Chain*.lean}. In Section 9, the comparison behind Proposition 9.1 says that, for any phases $\psi_p$, couplings
$|J'_p|\le J_p$ and every $\alpha$, the expectation of $\cos(\theta_\ell-\alpha)$ in the $U(1)$ model with weights
$e^{J'_p\cos(\theta_p-\psi_p)}$ is at most that of $\cos\theta_\ell$ in the model with weights $e^{J_p\cos\theta_p}$. The
formal proof checks the positivity behind it one plaquette at a time, so plaquettes with the same edge vector up to sign need not be
combined, as they are in [U1]. The proof of Proposition 9.1 gives the constants $n$ and $n\beta$, but
the Lean statement uses the constants $2n$ and $2n\beta$ of [U1], which follow by monotonicity in $\beta$. Proposition 9.3 uses a unitary gauge
chosen for each fixed Higgs configuration, so no measurable section is needed. The limit $\kappa\to\infty$ is a
concentration argument on $SU(2)$ that uses only the invariance of Haar measure, its full support and Fubini's theorem.

\subsection{Sections 3--4: the regularization}
In Lean, the construction of Section 3 is a function from frozen sets to slit domains (\lean{U1/Regularization/}, and
\lean{U1/Geometry/} for the geometry). The grid of the construction is a product of one-dimensional partitions, and its properties (G1)--(G5) follow
from one-dimensional facts in each direction. Both phases of the construction are iterations to a fixed point, with explicit
bounds on the number of steps. For its submodular cut functionals, the smallest minimizers are intersections of all minimizers. We formalize the analysis of
Section 4 for every grid that satisfies (G1)--(G5). The
isoperimetric bounds of Theorem 4.5 and Lemma 4.11 use the discrete Loomis--Whitney inequality [LW49, Theorem 2], which we
prove by slicing and the Cauchy--Schwarz inequality (\lean{U1/Geometry/LoomisWhitney.lean}). In the cut rule of
Definition 3.18, the selection of a fragmented pair is a parameter of the construction (the list of findings in [repo] has an entry on Definition 3.18:
any order fixed before $D$ works). Finally, \lean{U1.consMaps\_regSpec} proves Theorems 3.20 and 3.21 for every valid run of the construction.

\subsection{Section 5: the contour bound}\label{ss:mincut}
Theorem 5.1 is formalized in \lean{U1/MinCut/}, with its cubical lemmas in \lean{U1/Cubical/} and its counts of
lattice animals in \lean{U1/Trees/}. For the outputs of the construction it is proved by
\lean{U1.MinCut.thm\_5\_1\_of\_regSpec} in the form that the chain uses, the moment bound of (5.1). The proof of
\lean{U1.MinCut.thm\_5\_1} gives the tail bound of (5.1) with the sharper counting factor $2^{4|C|+2}$,
but the theorem is stated with the factor $2^{4|C|+5}$ of [U1]. We formalize the separators, the
Leaf Lemma, the charges and the classes of Subsections 5.4--5.6 for every selection of the cut rule.

\subsection{Section 6: Stage 1}
The first stage, a Mayer expansion to the Debye scale (\lean{U1/StageC/S6/}), controls the Debye-screened Coulomb gas on the
slit domain. The ingredients of this stage are the expansion with the forest formula and its coefficients, the screening mass, heat-kernel bounds on the slit
graph, the depletion estimates, and the Yukawa and Coulomb kernels of \lean{U1/Special/}. We state and prove the heat-kernel
bound (HK2) of Theorem 6.8 for the tail mass at a fixed time, a form implied by the exit-time form of [U1]. Appendix D, the only
place where (HK2) is applied, needs only this form.

\subsection{Section 7: Stage 2}
The second stage follows the paper's subsections.
\begin{itemize}
\item Subsections 7.0--7.5 and Appendix C (\lean{U1/StageC/S70/}): the expansion of G\"opfert and Mack [GM82, App.~E] on the slit
domain, walls and their tension, the collar, wall fields and classes, Proposition 7.22 and Theorem 7.27.
\item Subsection 7.6 and Appendix B (\lean{U1/StageC/S76/}): the bounds at a fixed configuration, with the per-cell form of
[BF80, (9.824)] (Proposition B.7).
\item Subsections 7.7--7.9 and Appendix A (\lean{U1/StageC/S77/}): the tree form of the activities, the link sum, the
Kirkwood--Salsburg system in the class algebra of [U1], a Beurling (weighted $\ell^1$) algebra, the proof that frozen flux costs area, and the deterministic area law
(Theorem 7.57).
\item The assembly described in \S\ref{s:arch}: \lean{U1/StageC/Assembly/}, and the position bound in
\lean{U1/StageC/Seed1/}.
\item Gaussian calculus (\lean{U1/Gaussian/}); tree-graph bounds, Kruskal's identity, the Beurling algebra and the polymer gas
(\lean{U1/Trees/}, \lean{U1/Cluster/}).
\end{itemize}

As an example of the analytic work, take Proposition 7.53, which shows that frozen flux costs area. The long wall fields are integer
fields on the bonds that vanish inside the cells of the expansion, are constant on each interface between cells and have
zero sum around every short closed walk; their classes $[N]$, the sums around closed walks, form a group
$\Gamma_{\mathrm{long}}$. For $r$ in it, $Z_r$ is the partition
function at fixed class $r$, $Z=Z_0$, and $\mathrm A(r)$ is the least $\ell^1$ norm of an integer field on the bonds whose
sums around the cycles of the slit graph are those of $r$; the proposition states $Z_r\le e^{-\sigma'\mathrm A(r)}Z$, where
$\sigma'$ is the tension $\sigma_V$ of Theorem 7.57 (\S\ref{s:arch}). In [U1], each configuration of class $r\neq0$ contains
an irreducible family of wall polymers of class $r$, one in which no nonempty subfamily has class $0$. Put
$\omega=e^{\sigma'\mathrm A}$ and $C_{\mathrm{FF}}=\sup_s\omega(s)Z_s/Z$. A union bound over these families and the
re-expansion of each as a seed (Theorems 7.27(c) and 7.49) leave partition functions $Z_s$ at shifted classes $s$, each at
most $C_{\mathrm{FF}}Z/\omega(s)$. Since $\omega(r)\le\omega(r-s)\,\omega(s)$, the weight $\omega(r-s)$ of the shift is left
over; Theorem 7.49(a) and the bound of Lemma 7.48 on the extensions of a seed absorb it, and with that of Proposition
7.52 on the sum over
families this gives $\omega(r)Z_r/Z\le\frac2{31}C_{\mathrm{FF}}$ for $r\neq0$. As $\omega(0)Z_0/Z=1$, it
follows that $C_{\mathrm{FF}}\le\max(1,\frac2{31}C_{\mathrm{FF}})$, and since $C_{\mathrm{FF}}$ is finite (Proposition
7.47), $C_{\mathrm{FF}}=1$, which is the proposition. The formal
version, \lean{prop\_7\_57} in \lean{U1/StageC/S77/FrozenFlux.lean} (named after the label \lean{prop:7.57}), is stated for any abelian group with a weight
$\omega\ge1$ such that $\omega(0)=1$ and $\omega(s+t)\le\omega(s)\omega(t)$, under the hypotheses that $Z_s\ge0$ (Lemma 7.42)
and $\sum_s\omega(s)Z_s<\infty$ (Proposition 7.47) and, over abstract types of families and extensions, Theorem 7.49(a),
the union bound with the re-expansion and the two bounds. The sums in these hypotheses take values in $[0,\infty]$, so
they need no summability hypotheses of their own. The last step is a separate lemma (\lean{le\_of\_sup\_bound}). The theorem
\lean{frozen\_flux} in \lean{U1/StageC/S77/AreaLawInput.lean} applies \lean{prop\_7\_57} to a structure whose fields are the objects of
Sections 7.1--7.8 for one output of the construction and the properties of these objects that the proof uses, and the
assembly in \lean{U1/StageC/Assembly/} fills these fields.

\subsection{What the interfaces had to make precise}\label{ss:guards}
The interfaces of Stage C had to state the inputs of Sections 6--7 in a form that the outputs of the construction actually
satisfy. The paper states several of them more generally than its proof uses them, and a formal interface that demands the
general form can be unsatisfiable. We call the restrictions that
make such an interface satisfiable guards; the following examples show the kind of precision that was needed.

Theorem 7.57 bounds the Villain loop $W_{G'}(C)$ on the slit domain $G'$ in terms of its minimal cut area $A_{G'}(C)$. The
paper proves it by a case split: either some bond of the slit graph crosses the rectangle, or none does. Only
in the first case is the seed set $X_1$ of the expansion nonempty. An interface that asked for Stage C data on every output
would be unsatisfiable, since data with $X_1=\emptyset$ would force $W_{G'}(C)\le0$, while $W_{G'}(C)>0$. The formal
interface therefore asks for the data only on crossing outputs, and on the others the bound is proved directly, from
$W_{G'}(C)=1$ and $A_{G'}(C)=0$.

The bounds of Section 7 are stated for every mass in a band, but their inputs exist only at the actual screening mass of
Section 6. The interface for Theorem 7.57 asks for them only at the one mass where the chain uses them. Similarly, the
position bound of Proposition B.7 needs a per-cell constant that does not depend on the Villain coupling $\tau$: its formal
statement fixes the constants outside the quantifier over $\tau$, and it is proved that each factor of the per-cell constant, measured in units of the screening mass, is bounded
uniformly in $\tau$ at the canonical point.

The other guards are of the same kind. The per-run fields are required only for valid runs, for loops of
at least the minimal length, for frozen sets inside the box and for crossing outputs; the seed bound with the loop present only for seeds
that contain $X_1$; and some hypotheses of the lemmas leading to Proposition B.7 are bounded quantifiers, which in the unbounded
form could not hold. Guards also appear in earlier sections: the rooted minimizers of the contour bound lie in the box and have
the loop $C$ as their boundary, as the paper's minimizers do, and on the output of the construction the map from sites to the $\mathcal U$-cells, the unions of cells from which the
polymers of the expansion are built, is onto (\lean{Construction.outWallGeom\_ucell\_surjective}). The audit of satisfiable
hypotheses (\S\ref{s:audits}) records these guards. Its probes, Lean files kept outside the library and compiled against it, show for each guard that it is needed or that the
objects of the proof satisfy it, except for the guards on the length of the loop and on the frozen sets, which [U1] itself
imposes, and the one on minimizers, which holds by the definition of the rooted minimizers.

\subsection{The appendices and the supplement}
Appendices A, B and C, which carry [BF80, Section 9.1], [BF80, Section 9.8] and [GM82, Appendix E] over to slit domains,
are formalized with the subsections of Section 7 listed above. Appendix D (heat kernel, coarse-to-fine transfer
and covariance bounds on slit domains) is formalized with Section 6, and the constants of the supplement are in
\lean{U1/Numerics/} (\S\ref{s:numerics}).

\section{Written-out proofs and their refereeing}\label{s:blueprints}

The steps of [U1] that carry arguments of [GM82] and [BF80, Section 9] over to slit domains, with constants made explicit,
cannot be formalized until the adapted arguments are written out. We therefore wrote out each of these parts as a self-contained document, which the formalization then followed. Six documents
do this, for Stage 1 (Section 6, with Appendix D and the supplement), Subsections 7.0--7.5, Proposition 7.22 with
Appendix C, Subsection 7.6, Appendix B, and Subsections 7.7--7.9 with Appendix A. Three more write out the steps that
[U1] omits in Sections 3--4, the contour bound of Section 5 and the measure theory of Section 9. The nine documents have
233 pages in all.

All the documents have the same form. Each states its inputs (the results it takes from other parts) precisely and in the
form in which it uses them, and its outputs (the results it supplies to other parts). Every step is marked as taken unchanged from
a source, proved in full, or an input; a step taken from a source is cited by equation and page, and equations quoted from
the sources carry page references. If a step could not be completed, it is marked as a gap, with the missing piece stated.
Results of [U1] are cited by their numbers there.

Each document has a referee report, written with generative AI tools separately from the writing of the document it
checks. Each report re-derives all proofs line by line, recomputes all constants, checks that each input is proved
elsewhere or assigned to another part, and lists its findings by severity. The reports check the quoted equations
against the sources or against notes that transcribe them, apart from a few that they take as cited. We archive each document with the corrections made after its review,
together with its referee report, in the record [repo]. The current versions, with the
corrections of the findings list applied, form Part S4 of [U1]. The findings that concern [U1] itself are in the list
of findings.

In Lean, the modules of Sections 3--7 follow the documents statement by statement. The
interfaces of these modules are the documents' inputs and outputs, and their docstrings cite the document's statement and the paper result.
The documents also go beyond the paper in places. For example, they state the seeded sums of Lemma 7.48 for a class of wall
fields defined by local primitives. The fixes made in the documents are among the findings.

\section{Certified numerics}\label{s:numerics}

The proof uses numerical constants in three ways: the threshold $\Kstar=377.38$ and the explicit string tension of the second
assertion; the value $\vCb=(-\Delta_{\mathbb Z^3})^{-1}(0,0)$ of the lattice Green's function at the origin, half of Watson's integral; and the many inequalities between constants in the
supplement of [U1] and in the written-out proofs. We certify all of them in Lean, in \lean{U1/Numerics/} or, for some claims of the written-out proofs, where they are used; \S\ref{s:appE} uses the same method for the sign conditions
of Theorem E.8.

\subsection{The threshold}
Lemma 2.6 bounds the density $\delta=e^{-c_\delta(K)\beta}$ of frozen plaquettes through a saddle-point exponent
$c_\delta^{\mathrm{sp}}(K)$, and the Peierls estimate of Section 5 needs $c_\delta(K)/(2K)>6\pi^2\vCb=14.96613\ldots$; the
number $14.9662$ below is this value rounded up. We certify the values of $c_\delta^{\mathrm{sp}}(K)/(2K)$ quoted in Lemma 2.6 through a
parametrization $K=e^t/(2t)$, rational brackets for the saddle point and Taylor bounds on $\exp$ checked by \lean{norm\_num}.
In particular $c_\delta^{\mathrm{sp}}(K)/(2K)\ge14.9663$ for $K\ge377.38$, and the root of $c_\delta^{\mathrm{sp}}(K)/(2K)=14.9662$ is
unique and lies in $[377.36345,377.36355]$. In the proof of the qualitative assertion, $\Kstar$ enters only through the contour bound, which the library proves
for every $K>\Kstar$.

\subsection{Watson's integral}
The bounds
\[
0.2527310098586\le\vCb\le0.2527310098631
\]
reduce to two inequalities between rational numbers, one for each bound, each built from a head of the series expansion of
$\vCb$ and a bound on its tail. Both
are decided by the kernel (\lean{decide +kernel}), which adds no axiom; the resulting theorem is \lean{U1.Numerics.vCb0\_bounds}, and it gives
$2.494355087\le\pi^2\vCb\le2.494355088$ (\lean{U1.Numerics.pi\_sq\_vCb0\_bounds}). The explicit string tension and the
statements for large $\beta$ use these bounds.

\subsection{The symbolic constants}
The paper leaves some constants symbolic, among them the parameters $\mu$ and $\kappa_S$ of
Sections 6 and 7 (item 12 of [U1, S1.1.1]) and the Pauli--Villars parameter $\lambda_{\mathrm{PV}}$ (item 13), and states the conditions
they must satisfy. In the formal
proof we fix them, together with the parameter $C$ of Theorem 6.5 (not the loop $C$):
\[
C=\tfrac14,\qquad\mu=4401,\qquad\kappa_S=7,\qquad\lambda_{\mathrm{PV}}=\lambda_\star(\kappa_S,\mu):=e^{-(\kappa_S+\mu/2+6)}=e^{-2213.5},
\]
and take $\theta_0=\frac1{100}$, $\eta_H=0.62$, $p_4=15$ and $c_\lambda=\frac1{24}$ from the paper. We choose the constants in an
order in which each condition concerns only constants already chosen: the absolute constants and the heat-kernel constants;
then $c_{10}=\frac79r_C$, with $r_C=\kappa_0/2\approx2.8\cdot10^{-183}$, and $c''_{10}=2200$, which is certified admissible (the
least admissible value is about $2137.3$); then $\mu=1+2c''_{10}$; then $\kappa_S$; then $\lambda_{\mathrm{PV}}$; and finally
$\beta$ large. This order is not circular, because no condition bounds $\mu$ or $\kappa_S$ from above, and $c''_{10}$ involves none
of $\mu$, $\kappa_S$, $\lambda_{\mathrm{PV}}$ and $\beta$. Each condition has a certificate in \lean{U1/Numerics/}, most of them in \lean{U1/Numerics/StageC/};
for example, \lean{c10pp\_certificate} certifies the condition of Lemma A.6 on $c''_{10}$, which with $\mu=1+2c''_{10}$
gives that of Proposition B.7, and \lean{T730\_global} certifies condition (7.30), which is the binding condition on $\kappa_S$.

\subsection{The constants of the written-out proofs}
In the six written-out proofs of Sections 6 and 7 and their appendices,
every numerical claim is inventoried with its location, its kind (arithmetic, parametric over a stated range, definitional or analytic)
and whether it holds as written. The arithmetic and parametric claims, except the two figures of a numerical experiment
described below, are also checked independently in 50-digit arithmetic. Lean lemmas in \lean{U1/Numerics/StageC/} certify $563$
claims, among them $96$ of the $98$ arithmetic and $465$ of the $516$ parametric ones; the other parametric and analytic
claims are proved where they are used, and the two remaining arithmetic claims, figures of a numerical experiment reported in a
remark, are checked against its recorded run. Of the $1677$ claims,
nine fail as written: seven roundings in the last digits, one wrong digit and one equality that holds only as an inequality.
Six more cannot be checked from the documents alone. All fifteen are corrected or resolved in the documents, without changing any conclusion. The inventory, with the status of each claim and the lemma
that certifies it where there is one, is the file \lean{U1/Numerics/StageC/CLAIMS.md} of the archive.

\section{Appendix E of [U1]}\label{s:appE}

Appendix~E of [U1] is formalized in \lean{U1/AppendixE/} and \lean{U1/AppendixEMain.lean}, in the namespace
\lean{U1.AppendixE}. These files are in the import closure of the root module, so the audits
and the build cover them. The formalization follows the proofs of the appendix.
Table~\ref{tab:formal} gives each result with its closed statement in \lean{U1/AppendixE/Statements.lean} and the theorem
that proves it. The remarks E.5, E.7, E.9 and E.11 are not results, and the numerical values quoted after Theorem E.8 are
not formalized.

\subsection{What the appendix reuses}
The appendix uses the definitions of the main formalization. The
Gibbs expectation of the appendix is the expectation of Section~2 (\lean{gibbsExp\_eq\_gexp}), and with the Wilson weight on
every plaquette it is the Wilson expectation of Theorem~\ref{thm:main} (\lean{gibbsExp\_wilsonW}). The dual formula of
Lemma E.1 is proved for general plaquette weights with the character integrals and Fourier series of the dual
representation (\lean{U1/Dual/}), by the steps that give the Villain case. Theorem E.2(b) and Proposition E.6(a) use the
Ginibre framework of Section~2 (\lean{U1/Correlation/}): the admissibility of $e^{\lambda\cos\varphi}$ and Ginibre's order,
composed with $\varphi\mapsto j\varphi$ and with products, give the monotonicity in every coefficient $\lambda_{p,j}$. Corollary
E.4, Proposition E.6 and the certificate below use the modified Bessel functions $I_\nu$ and their series (\lean{U1/Special/}).

\subsection{Where the proofs take other routes}
At three steps the formal proofs differ from those in [U1].
\begin{itemize}
\item Lemma E.3 is proved without Poisson summation on the lattice. With $g(y)=e^{-\|y\|^2}$ and its periodization
$G(y)=\sum_{m\in\Gamma}g(m+y)$, the Gaussian convolution identity and the unfolding of the integral over a fundamental domain $F$
of $\Gamma$ give $c\sum_{m\in\Gamma}e^{-\|m+x\|^2/2}=\int_FG(z)G(x-z)\,dz$ with $c>0$. Since $G$ is even, the Cauchy--Schwarz
inequality bounds the right side by its value at $x=0$. The lemma is also proved for discrete subgroups that are not of full
rank, with the factor $e^{-\|x-Px\|^2/2}$ for an orthogonal projection $P$ onto a subspace containing $\Gamma$.
\item In Theorem E.2(a), the plaquettes with coupling $t_p=0$ are handled directly instead of by the limit $s\downarrow0$. The
cycles that contribute form a coset of the sublattice of cycles vanishing on these plaquettes, and the form of Lemma E.3
with a projection factor applies to it.
\item In Proposition E.12, Poisson summation for the one-dimensional theta functions comes from Mathlib's summation formula
for quadratic exponentials. For the ratio $R_d$ of theta functions that [U1] uses, with $d$ frozen faces, it gives
$(1-3q)/(1+q)\le R_d\le1$ with $q=e^{-2\pi^2\tau/(6-d)}\le e^{-\pi^2\tau/3}$, in place of
the bound $(1-2\varrho)/(1+2\varrho)$ of [U1], and the conclusion for $\tau\ge3$ is the same.
\end{itemize}

\subsection{The kernel decision for Theorem E.8}
On the boundary of the cube the cycles are the multiples of the sum of the
faces (\lean{mem\_cycles2\_cube\_iff}); the cell counts, the incidences and $\partial\partial=0$ of the cube are decided by the
kernel. Lemma E.1 then gives the closed form $\mathcal W(x)=(A_C+xB_C)/(A_0+xB_0)$ of [U1] for the loop around $p_0$ as a function of the coefficient $x=c_1$ of the weight on $p_0$, so $\mathcal W'$ has the sign of
$S=A_0B_C-A_CB_0$, and the derivative with every face perturbed has the sign of a second number $U$. Both are series in the
coefficients $c_k$ of the weight, homogeneous of degree $11$. A soundness lemma (\lean{cube\_signs\_of\_bounds}) turns rational
enclosures of $c_k$ for $k\le H+2$, together with a geometric bound on the remaining coefficients, into rational upper bounds
for $S$ and $U$; here $H=4$.
\begin{itemize}
\item For the Villain weight, $c_k=(15/16)^{k^2}$ is rational, and $(h+6)^2\ge36+12h$ gives the geometric bound
$c_{6+h}\le c_6(15/16)^{12h}$ for $h\ge0$.
\item For the Wilson weight $w^W_8$, homogeneity allows $c_k=I_k(8)$. Sixteen terms of the series
$I_k(8)=\sum_{m\ge0}4^{2m+k}/(m!\,(m+k)!)$ and a geometric remainder enclose $I_k(8)$, and $I_{k+1}(8)\le4I_k(8)/(k+1)$ gives the
geometric bound.
\end{itemize}
As for Watson's integral, the kernel decides (\lean{decide +kernel}) that the resulting rational
upper bounds are negative. The bounds give $S\le-0.277$ and $U\le-0.325$ for the Villain weight and $S\le-0.2529\,I_0(8)^{11}$ and
$U\le-0.2958\,I_0(8)^{11}$ for the Wilson weight. The margins are large, so the low truncation suffices.

\section{Audits}\label{s:audits}

The proof checker does not notice if a statement says less than the paper, if a hypothesis is unsatisfiable, or if a build
depends on files that are not in the repository. The audits check for each of these. Like the referee reports on the written-out proofs, they
were made separately from the writing of the formal proofs. The audit reports are in the
directory \lean{audit/} of the Lean archive and, for the release checks on the audited commit \lean{e8e86d3}, in a separate file of
[repo] (\S\ref{s:stats}).

\subsection{Statements}
The audit of the main results compares each Lean statement of a paper result with its statement in
[U1], clause by clause: quantifiers and their order, ranges of parameters, boundary conditions, normalizations and the
objects quantified over. Deliberate generalizations are recorded as such. Definition 1.1 (the Wilson and Villain measures, the Wilson loop and the area law), both
assertions of Theorem 1.2 (with $\Kstar=377.38$), the infinite-volume form of the area law (Remark 8.1) and
Proposition 9.1 (more general than in [U1]) are faithful, and Corollaries 1.3 and 1.4 in the paper's form are
\lean{U1.Main.cor\_1\_3\_rel} and \lean{U1.Main.cor\_1\_4\_rel} together with \lean{thm\_1\_2}. The statements of Section 2 match the paper, with two restrictions
that no statement of a main theorem involves: Lemma 2.2 is stated without the uniqueness of the mixture $\omega_\beta$, and
Lemma 2.3(d) for couplings on $D$ that are all equal to $s$, as $s\to\infty$. The interfaces restate the results of [U1] that
they cite, field by field. A separate audit finds that the nine closed statements of Appendix~E, those of its eight results and of the realized weights, match the text of [U1] without extra
hypotheses, and Lean probes show that each of their hypotheses is satisfied by the paper's own objects: the Wilson and
Villain weights are plaquette
weights, Villain weights are Villain mixtures, the Wilson weight is of Ginibre type, a one-plaquette complex realizes its
own weight, and $\partial\delta_{p_0}\neq0$ on the cube. Both audits were made against version 3 of [U1]; version 4 states Definition 1.1,
Theorem 1.2, its corollaries and the results of Sections 2, 8 and 9 and of Appendix E with the same mathematical
content.

\subsection{Satisfiable hypotheses}
Every hypothesis structure on the chain from the construction to Theorem 1.2 is inhabited
by closed terms of the library, since the proofs of the main theorems build each interface at the canonical
parameters. These structures are satisfiable because of the guards, and the
probes in \lean{audit/probes/} check the guards as described in \S\ref{ss:guards}; all $38$ probe files compile against the
audited commit.

\subsection{The library}
The release checks build the library from a fresh export of the audited commit and run \lean{\#print axioms} on every
theorem of Theorem~\ref{thm:formal}, with the result stated there.
The source contains no \lean{sorry}, no \lean{axiom} declaration and no \lean{native\_decide}, and no constant of the
library uses \lean{sorryAx}. Every constant stored in the compiled library is replayed through the kernel, which accepts
all of them. The theorems of Theorem~\ref{thm:formal} with all their dependencies, and separately every named constant of
the library with its dependencies, are exported with \lean{lean4export}; both exports contain only the same three
axioms, and two independent kernel implementations, \lean{nanoda} and \lean{lean4lean}, accept both. The report of the
release checks (\S\ref{s:stats}) gives the details.

\section{Findings about the paper}\label{s:findings}

We recorded $70$ entries about version 1 of [U1]: $5$ errors, $11$ gaps and $11$ unstated hypotheses, besides $43$ points
of presentation, notation or simplification. They include every place where the formalization, the written-out proofs,
their referee reports or the audits found a statement or proof wrong, incomplete or relying on something unstated. For each, the list gives replacement text for [U1] and, where it applies, how the formal proof
and the written-out proofs treat it. No entry changes
Theorem~\ref{thm:main} or its corollaries, and where an entry changes a statement of [U1], the paper's proofs already use the new
statement. The list is the file \lean{changes.md} of the record [repo], and \lean{PROVENANCE.md} there says for each entry where it was
found and which documents are involved, among them the findings ledger \lean{FINDINGS.md} of the Lean archive. Versions 2 and later of [U1] apply every entry
that is not marked optional.

The five errors are statements or proof steps that are false as written. Display (A.3) takes the supremum over the
interpolation parameters inside the sum over elementary terms, while Proposition A.7 combines all terms with one link datum and
bounds that combination uniformly in the parameters, which needs the supremum outside the sum; the corrected form has the
same proof and the same constants. Section D.3(c) bounds the number of points at graph distance $k$ in a slit graph by
$4k^2+2$, the size of an $\ell^1$-sphere of $\mathbb Z^3$, which fails on slit graphs: in a three-dimensional H-tree the sphere
of radius $189$ about the root has $2^{18}=262144$ points, while $4\cdot189^2+2=142886$. What the proof uses is the bound
$\sum_ye^{-a\,d(x,y)}\le64a^{-3}$ for $0<a\le2$, which follows directly from $d\ge\|\cdot\|_1$. Proposition 7.22 is stated for
a label on a region, which does not determine the objects of the expansion; it is proved and used for wall fields, and the
fix states it for them. In Lemma 7.29(f), the claim that the ratios $\mathcal Z_p(X)/Z$ are unchanged holds only for
$X=\emptyset$; the error is harmless, since from Lemma 7.29 on the paper builds every activity and every $\mathcal Z_p(X)$ with
the modified objects. Finally, the growth constant $K_g$ of Appendix B, and the same count after display (A.9), omit the
rounding to lattice cells; only the independence of $K_g$ from $\tau$ is used later, so nothing else changes.

The eleven gaps are steps that are missing or only asserted. Among them, Lemma 3.5 is stated without proof; the
reference density of Section 6 is taken in infinite volume, where the paper neither defines it as a limit over finite volumes
nor proves the bound it uses; Lemma C.1 and
Proposition 7.22 use charge moments that the paper does not state; absolute convergence in Theorem 7.27 is proved only for
the objects built with the modified covariance, which are the only ones used later; and display (A.9) puts a distance factor
on links of the first type, which have no covariance line, so that Proposition B.7 cannot pay for it. The fix drops the
factor for these links, and since the count of link data (Lemma A.6) never uses it, all constants are unchanged. Among the
simplifications is the sharper counting factor $2^{4|C|+2}$ in the tail bound of Theorem 5.1, noted in \S\ref{ss:mincut}.

\paragraph{Findings about the sources.} The paper already records its corrections to [B78] and [BF80] (in the proof of
Lemma A.1, in Remark A.5 and in Proposition A.7), and the formal proof uses them. The referee report on the written-out proof of
Appendix A found one more, which [U1] has recorded in Remark A.5 since version 2: in [BF80, pp.~213--217] the sums are
listed in the reverse of the order in which they are performed, so the constraint of the step 3$\Sigma$, that each set
contain one of the cubes ``mentioned in 10$\Sigma$'', refers to the variable of an inner sum. The count of Proposition A.4 instead uses a valid order, in which each constraint links a variable only to
variables outer to it.

\section{Reproduction}\label{s:stats}

The Lean archive of [repo] is a git archive of the release files of a commit that differs from the audited commit \lean{e8e86d3} only in its
README. The archive pins Lean \lean{v4.35.0-rc3} and Mathlib at
commit \lean{c55e6e786f49}. With \lean{elan} installed, the three commands of its README, \lean{lake exe cache get},
\lean{lake build U1} and \lean{lake env lean PrintAxioms.lean}, fetch the Mathlib build for the pinned commit, build the
library and print the statements and axioms of the theorems of Theorem~\ref{thm:formal}. A clean
build of the library took $382$ seconds of wall-clock time on a 60-core machine, with a peak of $3.7$\,GiB in its largest
process. The release checks were run on \lean{e8e86d3}, and their report
\lean{release-checks-e8e86d3.md} in [repo] gives the figures of the checks not given here. The audit reports in
\lean{audit/} describe earlier commits, most recently \lean{254a4d3} and \lean{1873b51}, whose library, with comments
removed, is that of \lean{e8e86d3}.

The seventeen theorems of Theorem~\ref{thm:formal} are also registered in the Palomar registry of machine-checked Lean
formalizations, as entry \lean{PALOMAR-2026-11-28-000043} [Pal]. The registered files, commit \lean{9f8ec8a} of [gh], are
the Lean files of the archive, apart from the audit probes, ported to Lean's module system, with the declarations that
the seventeen statements reach moved into a single file, \lean{U1/Defs.lean}; the README of [gh] lists every change. The
file \lean{Challenge.lean} of [gh] states the seventeen theorems with copies of the definitions they use and, without
proof, eight lemmas and instances that these definitions use. In Palomar's verification, \lean{lake comparator} checked
that each of these twenty-five declarations is proved in [gh] with the same statement as in \lean{Challenge.lean}, built
from the same definitions, and that the proofs use no axioms other than the three of Theorem~\ref{thm:formal}; the
kernels \lean{nanoda} and \lean{con-ron} and Lean's own kernel accepted the proofs.

\section{Conclusion}\label{s:conclusion}

We draw two lessons that may carry over to formalizations of other long analytic proofs. First, arguments that a paper
borrows ``with changes'' are best written out in full, inputs and outputs included, before anyone formalizes them. Second,
when the parts of a proof are joined by interfaces, each interface needs its own check that the objects the proof
actually produces satisfy it (\S\ref{ss:guards}).

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\end{document}